\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E56}
\definecolor{accent}{HTML}{006568}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Sharp Kolmogorov and Wasserstein Rates for Quicksort},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Z}{\mathbb Z}
\title{\bfseries\color{ink}Sharp Kolmogorov and Wasserstein\\Rates for Quicksort}
\author{Christopher D. Long}
\date{December 8, 2026}

\begin{document}
\maketitle
\begin{abstract}
For the centered Quicksort comparison count divided by the input size
$n$, we prove that the Kolmogorov distance and every Wasserstein
distance of fixed finite order to the limiting law are asymptotic to
positive constants times $(\log n)/n$. This establishes the rates
proposed by Fill and Janson. We identify the constants in terms of the
limiting density and obtain uniform first corrections for both the
distribution function and the lattice probabilities. A martingale
coupling determines the Fourier correction. To control optimal
transport in the tails, we extract a smooth component at a random
scale with a bounded inverse moment.
\end{abstract}

\section{The rate problem}

Let $C_n$ count the key comparisons in Hoare's Quicksort~\cite{Hoare}
on $n$ distinct keys. At each call on at least two keys a fresh uniform pivot is
compared once with every other key in the sublist. Put $C_0=0$ and
write
\[
 H_n=\sum_{j=1}^n j^{-1},\qquad \mu_n=\E C_n=2(n+1)H_n-4n,\qquad
 Y_n=(C_n-\mu_n)/n\quad(n\ge1).
\]
The mean follows from the split recurrence \cite[(1.1)]{FJ}.
All logarithms are natural. By R\'egnier~\cite[Theorem~1]{Reg} and
R\"osler~\cite[Theorems~2.1 and 3.1]{Ros}, $Y_n$ converges in law
to a centered variable $Z$ satisfying
\begin{equation}\label{eq:fixed}
 Z\ \overset d=\ UZ_1+(1-U)Z_2+g(U),\qquad
 g(u)=1+2u\log u+2(1-u)\log(1-u).
\end{equation}
Here $U$ is uniform on $(0,1)$ and $Z_1,Z_2$ are copies of $Z$, all
independent. Take $0\log0=0$. Write $F$ for the distribution function
of $Z$ and $f$ for its density. We use that $f$ is strictly positive on
$\R$ and that both $f$ and its characteristic function are Schwartz
functions \cite[Theorems~2.9 and 3.1, Corollary~4.2]{Smooth}.

Let $d_{\rm KS}$ denote the supremum distance between distribution
functions. For $1\le p<\infty$ write $W_p(X,Y)$ for the infimum
of $\|X'-Y'\|_p$ over all couplings of the two laws. This is the
metric $d_p$ of Fill and Janson~\cite{FJ}. On the line the quantile
coupling attains the infimum simultaneously for all such $p$
\cite[Theorems~I and IX]{Dall}, \cite[author version, p.~2]{FJ}.
It suffices to apply the result to bounded truncations and pass
to the limit in $L^p$, since truncation preserves quantile order.
We use generalized inverses
$G^{-1}(u)=\inf\{x:G(x)\ge u\}$, $0<u<1$.

\begin{theorem}\label{thm:rates}
Set $r_n=(\log n)/n$ and $x_m=(m-\mu_n)/n$. Uniformly in $x\in\R$
and $m\in\Z$, respectively,
\begin{align}
 \Pr(Y_n\le x)&=F(x)-r_n f'(x)+o(r_n),\label{eq:cdf}\\
 n\Pr(C_n=m)&=f(x_m)-r_n f''(x_m)+o(r_n).\label{eq:mass}
\end{align}
In particular, for each fixed $1\le p<\infty$,
\begin{align}
 \lim_{n\to\infty}\frac{d_{\rm KS}(Y_n,Z)}{r_n}
   &=\|f'\|_\infty,\label{eq:ks}\\
 \lim_{n\to\infty}\frac{W_p(Y_n,Z)}{r_n}
   &=\left(\int_{\R}\left|\frac{f'(x)}{f(x)}\right|^p
                                  f(x)\dd x\right)^{1/p}.\label{eq:wp}
\end{align}
Both constants are finite and strictly positive.
\end{theorem}

\paragraph{Previous work.}
Fill and Janson \cite[printed pp.~2--3 of the revised manuscript]{FJ}
proved an $O(n^{-1/2})$ upper bound for each $W_p$ and a lower bound
of order $r_n$ for $p\ge2$. For $d_{\rm KS}$ their upper bound was
$O_\varepsilon(n^{-1/2+\varepsilon})$ for every $\varepsilon>0$.
Neininger and R\"uschendorf~\cite[Theorem~1.1]{NR} obtained order
$r_n$ in the Zolotarev metric $\zeta_3$ after matching variances.
Their Corollaries~3.3--3.4 also bound characteristic functions and
distances after smoothing. Neininger and Straub~\cite[Section~4.1,
(22)]{NS} give the corresponding upper bound for $\zeta_s$,
$2<s\le3$.
Citing Neininger and R\"uschendorf's 2002 result, Fill and Janson
proposed order $r_n$ for
both $W_p$ and $d_{\rm KS}$ in the revised introduction. Their
earlier preprint~\cite[pp.~2--3]{FJearly} discusses the
$n^{-1/2}$ scale instead.
Equations \eqref{eq:ks} and \eqref{eq:wp} give leading constants
for the normalization used in the revised question.

Bollob\'as, Fill and Riordan~\cite[Theorem~1 and the following sentence]{BFR}
answered the local limit question in \cite[Open Problem~6.2]{FJ}.
They obtained a uniform absolute error $O(n^{-19/18}\log n)$ in the
approximation of each probability by $f(x_m)/n$.
Equation \eqref{eq:mass} identifies the next term, of order
$(\log n)/n^2$ in the probabilities. It gives an absolute error
estimate even where the leading density is small.

There is also a natural coupling from successive insertions in a
binary search tree. For normalization by $n+1$, Bindjeme and
Fill~\cite[Theorem~1.4]{BF} computed its exact mean square error.
Neininger~\cite[Theorem~1.1]{Nei} proved a central limit theorem for
the residual and Fuchs~\cite[Theorem~1]{Fuchs} gave its absolute moment
asymptotics. The norm of the residual in that coupling has order
$\sqrt{r_n}$. Minimizing over couplings changes the order.

\paragraph{Proof strategy.}
The martingale residual is conditionally centered. Its variance yields
a first variation of the characteristic function, which we control up
to the edge of the lattice frequency interval. Inversion gives
\eqref{eq:cdf}--\eqref{eq:ks}. The CDF expansion then identifies the
displacement at each fixed quantile. Integrating the displacement
requires a separate estimate near the endpoints of the quantile
interval. Sections~\ref{sec:smoothing}--\ref{sec:transport} establish
that estimate by smoothing a centered perturbation with the other
child of a split. All constants may depend on fixed moment orders.

\section{The tree martingale and its residual}\label{sec:tree}

Use the number of external slots $N=n+1$ as size and put
\[
 M_N=\frac{C_{N-1}-\mu_{N-1}}{N},\qquad
 L_N=1+\log N,\qquad s_N=L_N/N,\qquad N\ge1 .
\]
For $N\ge2$ take $j$ uniform on $\{1,\ldots,N-1\}$, $k=N-j$,
$a=j/N$, $b=k/N$. The split recurrence is
\begin{equation}\label{eq:split}
 M_N\ \overset d=\ aM_j+bM_k'+c_N(j),\qquad
 c_N(j)=\frac{N-2+\mu_{j-1}+\mu_{k-1}-\mu_{N-1}}{N},
\end{equation}
with independent children conditional on the split. Uniformly in $j$,
$c_N(j)=g(a)+O(N^{-1})$, since
$\mu_{j-1}=2j\log j+(2\gamma-4)j+O(1)$ also holds for $j=1$,
where $\gamma$ is Euler's constant.

\begin{lemma}\label{lem:residual}
There is a coupling $Z=M_N+D_N$ with
\begin{equation}\label{eq:residual}
 \E[D_N\mid M_N]=0,\qquad
 \|D_N\|_q=O_q(\sqrt{s_N})\quad(2\le q<\infty),\qquad
 \E D_N^2=\frac{2\log N}{N}+O(N^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
We give the estimates directly to keep track of the conditioning.
Grow a random binary search tree by inserting at a uniformly chosen
external slot each time. The ranks of successive insertions are
independent and uniform on the available ranks, so each finite
relative order is uniform. Each key contributes one comparison per
ancestor. The internal path length thus has law $C_{N-1}$, also
seen by splitting at the root. Write $\mathcal F_N$ for the history
with $N$ external slots and $T_N$ for the next insertion depth,
starting with the empty tree at depth zero.

The sum of external depths equals the internal path length plus
$2(N-1)$, since one insertion increases the two sums by $T_N+2$
and $T_N$, respectively. Thus $\E[T_N\mid\mathcal F_N]$ is that
external sum divided by $N$. Centering the update gives
R\'egnier's martingale \cite[Proposition~3]{Reg} with increments
\[
 M_{N+1}-M_N=\frac{T_N-\E[T_N\mid\mathcal F_N]}{N+1}.
\]
The sum of $z^{\rm depth}$ over external slots increases by
$(2z-1)z^{T_N}$. Taking expectations and dividing by the new
slot count gives
\[
 \E z^{T_N}=\prod_{j=1}^{N-1}\left(1+\frac{2(z-1)}{j+1}\right).
\]
Thus $T_N$ has the law of a sum of independent Bernoulli variables
of total mean $O(L_N)$. Its centered $L^q$ norm is $O_q(\sqrt{L_N})$.
Indeed, in an even moment of order $2l\ge q$ each surviving term
has at most $l$ distinct factors, each occurring at least twice.
Each absolute centered moment of a Bernoulli variable of order at
least two is at most its mean. Summing gives $O_l(L_N^l)$.
Conditional centering costs at most a further factor two.

For a partial martingale sum $V$ and its next difference $W$ we use
\[
 \|V+W\|_q^2\le \|V\|_q^2+(q-1)\|W\|_q^2.
\]
For completeness, differentiate
$(\E|V+tW|^q+\varepsilon)^{2/q}$ twice. The derivative at zero
vanishes by conditioning. The second derivative is at most
$2(q-1)\|W\|_q^2$ by discarding the nonpositive term and applying
H\"older's inequality to $\E(|V+tW|^{q-2}W^2)$. Integrate twice
on $[0,1]$ and let $\varepsilon\downarrow0$. Iteration bounds the
squared norm of every finite tail starting at $N$ by
\[
 C_q\sum_{j\ge N}\frac{L_j}{(j+1)^2}=O_q(s_N).
\]
The martingale converges in each such $L^q$ to a variable with the
known limit law. Call it $Z$. Conditioning the limit gives the first
two assertions of \eqref{eq:residual}.

Finally $\Var T_j=2\log j+O(1)$ by the product formula, and
$\Var(\E[T_j\mid\mathcal F_j])=\Var M_j=O(1)$ by the external-depth
identity and the preceding norm bound. Orthogonality gives
\[
 \E D_N^2=\sum_{j\ge N}\frac{2\log j+O(1)}{(j+1)^2}
 =\frac{2\log N}{N}+O(N^{-1}),
\]
as claimed.
\end{proof}

This also follows by subtracting $\Var M_N$ from
$\Var Z=7-2\pi^2/3$ using \cite[(1.2)--(1.3)]{FJ}, or from
\cite[Theorem~1.4]{BF}. The $O(1/n)$ variance remainder printed in
\cite[Proposition~3, p.~340]{Reg} omits the logarithmic term.
Only the martingale assertion of that proposition is used here.

\section{First variation of the characteristic function}\label{sec:variation}

Use the Fourier convention $\widehat{\mu}(t)=\int e^{itx}\dd\mu(x)$.
Write $\phi_N,\phi$ for the characteristic functions of $M_N,Z$
respectively, and set
\[
 B_N(t)=\frac{\phi_N(t)-\phi(t)}{s_N}.
\]
We first determine this difference at fixed frequency. Uniform control
of high frequencies will be a separate step.

\begin{lemma}\label{lem:variation}
For all $N,t$ we have $|B_N(t)|\le Ct^2$. For each fixed $t\in\R$,
\[
 B_N(t)\longrightarrow t^2\phi(t).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:residual},
$s_N B_N(t)=\E[e^{itM_N}(1-e^{itD_N}+itD_N)]$.
Bounding the second-order remainder gives the first assertion. Expanding
one order further yields, uniformly in $N$,
\begin{equation}\label{eq:small}
 B_N(t)=\frac{t^2\E D_N^2}{2s_N}+O(|t|^3).
\end{equation}
Indeed, $\E|D_N|^3=O(s_N^{3/2})$ and
$\E[|M_N|D_N^2]\le\|M_N\|_2\|D_N\|_4^2=O(s_N)$.
The functions $B_N$ are equicontinuous on compact intervals.
Differentiating the same expectation bounds $s_N|B_N'(t)|$ by
$t^2\E[|M_N|D_N^2]/2+|t|\E D_N^2$.

With $\E_j$ denoting the uniform split average, put
\[
 R_N(t)=\E_j e^{it c_N(j)}\phi(at)\phi(bt)-\phi(t).
\]
For every $h\ge0$,
\begin{equation}\label{eq:quad}
 |R_N(t)|\le C_h N^{-1}(1+|t|)^{-h}.
\end{equation}
Replacing $c_N(j)$ by $g(a)$ costs $O(|t|/N)$ times a rapidly
decreasing bound because $\max(a,b)\ge1/2$. The remaining error is
the quadrature error for
$w(u)=e^{itg(u)}\phi(ut)\phi((1-u)t)$ on $[0,1]$, by \eqref{eq:fixed}.
It is bounded by $C N^{-1}(\|w\|_\infty+\int_0^1|w'(u)|\dd u)$,
by comparison on each mesh interval and adjusting the endpoints and
normalizing factor. The parenthesis decays faster than any inverse
power of $|t|$. Each differentiated term has a factor $\phi$ or
$\phi'$ at the larger argument, and $\int_0^1|g'(u)|\dd u<\infty$.

Subtracting the product of the two limiting transforms in
\eqref{eq:split}, one factor at a time, gives
\begin{equation}\label{eq:rec}
 B_N(t)=\frac{R_N(t)}{s_N}+\E_j e^{it c_N(j)}
 \left\{\frac{L_j}{aL_N}B_j(at)\phi_k(bt)
       +\frac{L_k}{bL_N}\phi(at)B_k(bt)\right\}.
\end{equation}
Replace each occurrence of $B_m(v)$ in this identity by $v^2\phi(v)$.
For fixed $t$ the resulting discrepancy tends to zero. Indeed,
$R_N(t)/s_N\to0$ by \eqref{eq:quad}. Couple the split to $U$ by
$j=1+\lfloor(N-1)U\rfloor$. Almost surely $a\to U$, $b\to1-U$,
both indices diverge and $L_j/L_N,L_k/L_N\to1$.
The characteristic functions converge uniformly on compact sets by
\eqref{eq:residual}. The two substituted terms have sum of absolute
values at most $t^2(a+b)$, and the expectation tends to
$t^2\phi(t)$ by \eqref{eq:fixed}.

Let $H(0)=0$ and
$H(t)=\limsup_{N\to\infty}|B_N(t)/t^2-\phi(t)|$ for $t\ne0$.
This function is bounded, and \eqref{eq:small} and \eqref{eq:residual}
give $H(t)\to0$ at zero. Subtract the substituted equation from
\eqref{eq:rec} and divide by $t^2$. The coefficients of the two
normalized child errors are bounded in modulus by $aL_j/L_N\le a$
and $bL_k/L_N\le b$. For almost every $U$ the child arguments tend
to nonzero limits when $t\ne0$. Equicontinuity on compact sets away
from zero allows us to use these limiting arguments in taking upper
limits. The errors are uniformly bounded, so reverse Fatou gives
\[
 H(t)\le 2\int_0^1 uH(ut)\dd u .
\]
Iterate with independent multipliers of density $2u$ on $(0,1)$.
Their product tends almost surely to zero, for instance because
infinitely many multipliers are below $1/2$. Bounded convergence
now gives $H(t)=0$.
\end{proof}

\section{Uniform Fourier bounds and inversion}\label{sec:inversion}

\begin{lemma}\label{lem:band}
For every $h\ge0$ there is a finite constant $C_h$ such that
\[
 |\phi_N(t)|+|B_N(t)|\le C_h(1+|t|)^{-h},
 \qquad |t|\le\pi N,\quad N\ge1.
\]
\end{lemma}

\begin{proof}
The constraint $|t|\le\pi N$ passes to both children since
$|at|\le\pi j$ and $|bt|\le\pi k$.

\paragraph{Excluding large peaks.}
Take $A=4\pi$. For some $\rho<1$,
$|\phi_N(t)|\le\rho$ on $A\le|t|\le2A$, $|t|\le\pi N$.
For large $N$ use compact uniform convergence and $|\phi(t)|<1$
away from zero, since $Z$ has a density. Every remaining nonempty
band has $N\ge4$. The support of $C_3$ contains 2 and 3. Taking an
extreme pivot propagates a consecutive pair of costs to each larger
size. Thus modulus one requires $t/N\in2\pi\Z$, impossible here.
Compactness handles the finitely many remaining sizes.

Induction on $N$ gives the same bound on $A\le|t|\le\pi N$.
Above $2A$ the larger child has argument of magnitude at least $A$,
so take absolute values in the transform recurrence from \eqref{eq:split}.
Set
\[
 D(R)=\sup\{|\phi_N(t)|:N\ge1,\ R\le |t|\le\pi N\}.
\]
For $R>2A$ the larger argument is at least $R/2$ in magnitude.
When $|t|\ge R$, the smaller one has magnitude below $A$ for
at most a fraction $2AN/(R(N-1))\le4A/R$ of the splits, by counting
the integers at both ends. Consequently
\[
 D(R)\le D(R/2)(\rho+4A/R).
\]
The nonincreasing function $D$ has a limit bounded by $\rho$ times
itself, so $D(R)\to0$.

\paragraph{Bootstrapping the decay.}
Let $m=\min(j,k)$, $v=mt/N$. Uniformly over the allowed frequencies,
\[
 E_N(t):=\E_j\max\{|\phi_m(v)|,|\phi(v)|\}\longrightarrow0
 \qquad (|t|\to\infty).
\]
Indeed, $|v|<T$ has probability at most $4T/|t|$. On the complement
use $D(T)+\sup_{|u|\ge T}|\phi(u)|$, then let $T\to\infty$.

For fixed $h$ let $P_K$ be the maximum of $(1+|t|)^h|\phi_N(t)|$
on the indicated intervals for $1\le N\le K$. At large $|t|$
the larger child in \eqref{eq:split} gives the bound
$2^h P_K E_N(t)$ for this weighted modulus. Choose a fixed
threshold so the coefficient of $P_K$ is at most $1/2$.
Below the threshold the bound is independent of $K$. Hence $P_K$
is bounded uniformly, proving the claim for $\phi_N$.

Define $Q_K$ analogously for $B_N$. In \eqref{eq:rec} the terms
involving a $B$ argument of magnitude at least $|t|/2$ contribute
at most $2^{h+2}Q_KE_N(t)$ after weighting. This allows a factor two
for $1/a$ or $1/b$ and counts both terms at an equal split.
For a smaller $B$ argument use $|B_j(at)|/a\le Ca t^2$ or its
counterpart. Its companion transform at the larger argument has
the decay just proved or the Schwartz bound. With exponent $h+2$
these contributions are bounded after weighting. The forcing term
is controlled by \eqref{eq:quad}, and bounded frequencies by
Lemma~\ref{lem:variation}. Again absorb the coefficient of $Q_K$
above a fixed threshold. All bounds are independent of $K$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:cdf}--\eqref{eq:ks}]
Write $I_N=[-\pi N,\pi N]$. By the two lemmas, $B_N$ restricted
to $I_N$ and extended by zero converges to $t^2\phi(t)$ in both
$L^1(\dd t)$ and $L^1(\dd t/|t|)$, using $|B_N(t)|\le Ct^2$ at zero.
The signed density $f-s_N f''$ has transform
$\psi_N(t)=(1+s_N t^2)\phi(t)$. In particular
\begin{equation}\label{eq:inv}
 \int_{I_N}|\phi_N(t)-\psi_N(t)|(1+|t|^{-1})\dd t=o(s_N).
\end{equation}
The integral of $|\psi_N|$ outside $I_N$, with the same weight,
is $o(s_N)$ by rapid decay. For $y_m=(m-\mu_{N-1})/N$, lattice
inversion gives
\[
 N\Pr(C_{N-1}=m)=\frac1{2\pi}\int_{I_N}e^{-ity_m}\phi_N(t)\dd t
 = f(y_m)-s_N f''(y_m)+o(s_N)
\]
uniformly in $m$. In particular the largest atom is $O(N^{-1})$.

For CDF inversion, let $\widetilde M_N$ be $M_N$ plus
independent uniform noise on $[-1/(2N),1/(2N)]$. Its CDF differs
from that of $M_N$ by at most the largest atom, since the cells
have disjoint interiors. Its transform is $\phi_N(t)J_N(t)$ with
$J_N(t)=\sin(t/(2N))/(t/(2N))$ and $J_N(0)=1$.
On $I_N$, inserting this factor costs at most
\[
 \int_{I_N}|\phi_N(t)|\,|1-J_N(t)|\frac{\dd t}{|t|}
 \le \frac{C}{N^2}\int_{I_N}|t|\,|\phi_N(t)|\dd t=O(N^{-2}).
\]
Outside $I_N$ write $t=2\pi Nl+u$, $u\in I_N$, $l\in\Z\setminus\{0\}$.
Lattice spacing implies $|\phi_N(t)|=|\phi_N(u)|$, even though the
lattice is shifted. Since $|t|\ge\pi N|l|$,
\[
 \frac{|J_N(t)|}{|t|}=\frac{2N|\sin(u/(2N))|}{t^2}
 \le\frac{|u|}{\pi^2N^2l^2}.
\]
Summing over $l$ gives another $O(N^{-2})$ by Lemma~\ref{lem:band}.

The CDF of $\widetilde M_N$ minus $F-s_N f'$ is continuous and
integrable by equality of total masses and finite absolute first
moments. Integration by parts gives its transform off zero as
$(\phi_N J_N-\psi_N)/(-it)$. The preceding estimates and
\eqref{eq:inv} bound its $L^1$ norm by $o(s_N)$. Fourier inversion
and the $O(N^{-1})$ cost of removing the noise yield
\[
 \Pr(M_N\le x)=F(x)-s_N f'(x)+o(s_N)
\]
uniformly on the line.

Finally $N=n+1$, $y_m=(n/N)x_m$, $Y_n=(N/n)M_N$ and
$s_N/r_n\to1$. Replacing $x$ by $(n/N)x$ in $F,f,f',f''$
costs $O(1/n)$ uniformly, by the mean value theorem and boundedness
of $x$ times each derivative involved. The mass prefactor changes by
$n/N$. This proves \eqref{eq:cdf} and \eqref{eq:mass}.
Taking the supremum gives \eqref{eq:ks}, with a finite positive
constant because $f$ is Schwartz and nonconstant.
\end{proof}

\section{Smoothing a centered perturbation}\label{sec:smoothing}

The expansion \eqref{eq:cdf} determines the first displacement of each
fixed interior quantile. Integrating those displacements requires control
near both ends of the quantile interval. We obtain that control by proving
an order bound in every finite Wasserstein distance. The key is to smooth
one child of a split by the other. Centering then makes the transport cost
quadratic in the size of the perturbation.

Fix $1\le p<\infty$ and let $S$ have probability density
\[
 h(x)=c_m(1-x^2)_+^m,\qquad m=\lceil p\rceil+2 .
\]
Constants denoted by $C_p$ may change at each occurrence and use this
particular choice of $m$.

\begin{lemma}\label{lem:bump}
If $D\in L^{2p}$ is centered and independent of $S$, then
\begin{equation}\label{eq:bump}
 W_p(S,S+D)\le C_p\|D\|_{2p}^2.
\end{equation}
\end{lemma}

\begin{proof}
First suppose $|D|\le 1/2$ almost surely. Let $G$ be the distribution
function of $S$. For $|d|\le1/2$ set
\[
 A_d(x)=G(x-d)-G(x)+dh(x),\qquad B_d(x)=h(x)+h(x-d).
\]
The maximum of $h$ between $x$ and $x-d$ is at most $C_pB_d(x)$.
Indeed, if the segment crosses zero, both endpoints lie in
$[-1/2,1/2]$, where $h$ is bounded below by a positive constant.
Otherwise use monotonicity on each side of zero.
Since $|h'|\le C_p h^{1-1/m}$, Taylor's formula gives
\[
 |A_d(x)|\le C_p |d|^2 B_d(x)^{1-1/m}.
\]
Consequently
\begin{equation}\label{eq:weighted}
 \int_{\R}\frac{|A_d(x)|^p}{B_d(x)^{p-1}}\dd x
 \le C_p|d|^{2p}\int_{-3/2}^{3/2} B_d(x)^{1-p/m}\dd x
 \le C_p |d|^{2p}.
\end{equation}
Here and below a quotient is set to zero where both numerator and
denominator vanish. The exponent $1-p/m$ is positive.

Write $G_1(x)=\E G(x-D)$ and $h_1(x)=\E h(x-D)$.
By centering, $G_1-G=\E A_D$. At each $x$, H\"older's inequality gives
\[
 |\E A_D|^p\le(\E B_D)^{p-1}
                  \E\left(\frac{|A_D|^p}{B_D^{p-1}}\right),
\]
with the ordinary triangle inequality when $p=1$. Since $\E B_D=h+h_1$,
integration and \eqref{eq:weighted} yield
\[
 \int_{\R}\frac{|G_1-G|^p}{(h+h_1)^{p-1}}\dd x
 \le C_p\,\E |D|^{2p}.
\]

For $0<v<1$ put $G_v=(1-v)G+vG_1$, $h_v=G_v'$ and $Q_v=G_v^{-1}$,
where inverses of distribution functions are left quantiles.
The positivity set of $h_v$ is an interval. It is the union of $(-1,1)$
and $(d-1,d+1)$ over $d$ in the support of $D$. Indeed strict inclusion
of a point in a translated interval persists in a neighborhood of $d$
of positive probability, and all these intervals meet $(-1,1)$.
Thus for $0<u<1$ implicit differentiation gives
\[
 \partial_v Q_v(u)=\frac{(G-G_1)(Q_v(u))}{h_v(Q_v(u))}.
\]
Changing variables $u=G_v(x)$ and using
$h_v\ge\min(v,1-v)(h+h_1)$, we get
\[
 \|\partial_v Q_v\|_{L^p(0,1)}^p
 =\int_{\R}\frac{|G_1-G|^p}{h_v^{p-1}}\dd x
 \le C_p\min(v,1-v)^{1-p}\E |D|^{2p}.
\]
The $p$th root is integrable in $v$ for every finite $p$.
Apply the fundamental theorem of calculus on closed subintervals of
$(0,1)$ and use Minkowski's integral inequality. As $v$ tends to
either endpoint, the distribution functions converge uniformly and the
quantiles converge at every continuity point of the limiting quantile,
by bracketing. The quantiles are bounded by $3/2$ in absolute value,
so convergence holds in $L^p(0,1)$. Coupling the endpoint quantiles by
a common uniform variable now proves \eqref{eq:bump} for bounded noise
of the specified size.

For general $D$, set $R=D\mathbf 1_{\{|D|>1/4\}}$ and
$D'=D-R-\E(D-R)$. Then $|D'|\le1/2$, $\|D'\|_{2p}\le 2\|D\|_{2p}$
and
\[
 \|D-D'\|_p=\|R-\E R\|_p\le2\|R\|_p\le8\|D\|_{2p}^2,
\]
since $|R|^p\le 4^p|D|^{2p}$. Apply the preceding estimate to $D'$
and couple $S+D'$ with $S+D$ using the same $S,D$.
\end{proof}

\section{Extracting a smooth component}\label{sec:extraction}

The law of $M_N$ is discrete. We will change it by at most one lattice
spacing to obtain a mixture of smooth densities. The mixture radii may
be small, so an inverse moment estimate is essential.

\begin{lemma}\label{lem:extraction}
For each $N\ge1$ there is a coupling of $M_N$ with $T+RS$, where
$S$ has the density above and is independent of the pair $(T,R)$, such
that
\begin{equation}\label{eq:extraction}
 |M_N-(T+RS)|\le N^{-1}\quad\text{almost surely},\qquad
 0<R\le1,\qquad \E R^{-p}\le C_p .
\end{equation}
\end{lemma}

\begin{proof}
Choose $\eta,\delta>0$ with $\delta<1/2$ and
$\theta=2^p(\eta+4\delta)<1$.
For a child of size $j$ in the external-slot convention, add to $M_j$
independent uniform noise on $[-1/(2j),1/(2j)]$.
The resulting density $q_j$ is constant on the half-open cells of
width $1/j$ centered at $(i-\mu_{j-1})/j$, $i\in\mathbb Z$, with value
$j\Pr(C_{j-1}=i)$. By \eqref{eq:mass}, $q_j\to f$ uniformly on compact
sets. Indeed at a cell center $x$ the argument of $f$ in that formula is
$jx/(j-1)$ and the prefactor changes by $j/(j-1)$.
Both effects vanish uniformly on compacts, as does the oscillation of
$f$ within a cell.

There are $j_0$, a fixed $0<r_0\le1$ and a finite subdensity
\[
 g_0(x)=\sum_{\nu=1}^d w_\nu r_0^{-1}h((x-z_\nu)/r_0),\qquad
 w_\nu>0,\qquad 1-\eta\le\sum_\nu w_\nu\le1,
\]
such that $g_0\le q_j$ for all $j\ge j_0$. To see this, choose a
continuous cutoff $0\le\chi\le1$ of compact support with
$\int\chi f>1-\eta/4$. Set $g_*=(1-\eta/4)\chi f$ and let $K$ be a
compact interval containing the closed unit neighborhood of its support.
On $K$ the gap $f-g_*$ is at least $(\eta/4)\min_K f>0$.
Convolution of $g_*$ with the density of $r_0 S$ approximates $g_*$
uniformly as $r_0\downarrow0$. For fixed $r_0$ a positive Riemann sum
approximates the convolution uniformly on $K$ by uniform continuity,
with all terms supported in $K$. Take the combined error small enough
to preserve half the gap and total mass at least $1-\eta$. The asserted
domination follows by compact uniform convergence.

We construct the coupling by induction on $N$. Fix $N_0\ge2$ with
$\delta N_0\ge j_0$. For $N<N_0$ take $T=M_N$, $R=1/N$ and $S$
independent. For $N\ge N_0$ sample the original split, then refer to the
smaller child as $j$ and the larger as $k$, breaking ties deterministically.
Write $a=j/N$, $b=k/N$ and let $c$ be the toll for this split. The exact
parent variable is $aM_j+bM_k'+c$.

If $j\ge\delta N$, generate a variable $V$ of density $q_j$ by using
component $\nu$ with probability $w_\nu$ and the residual subdensity
$q_j-g_0$ with its remaining probability, normalizing the residual
when it has positive mass. Obtain $M_j$ by rounding $V$ to the nearest
point of $(\mathbb Z-\mu_{j-1})/j$. This gives the exact smaller-child
law conditional on the split, after mixing all outcomes. Call the
selection of a component of $g_0$ a success. If $j<\delta N$, draw
$M_j$ directly from its law and count the trial as unsuccessful.

On success, $V=z_\nu+r_0 S$. Generate $M_k'$ independently and use
$aV+bM_k'+c$ as the approximation. Its radius is $ar_0\ge\delta r_0$
and the error is at most $a/(2j)=1/(2N)$. On any unsuccessful trial,
retain the exact smaller-child value just generated. Use a fresh,
independent inductive coupling $(M_k',T_k+R_kS)$ on the larger child,
and approximate the parent by
\[
 aM_j+bT_k+c+bR_kS .
\]
The radius is $bR_k$ and the error is at most $b/k=1/N$.
In each branch the larger child has the same marginal law and is
independent of the smaller-child draw given the split. Thus the exact
parent has its required law. Also, conditional on the split, branch,
component label when present, and the translation and radius, $S$
has density $h$. On success this conditioning excludes the rounded
smaller-child value, which depends on $S$. This proves the asserted
independence in the mixture.

At most a fraction $2\delta N/(N-1)\le4\delta$ of the original
splits skip the trial. The residual probability on a trial is at most
$\eta$. Since $b\ge1/2$, the resulting inverse moments
$B_N^*=\E R^{-p}$ satisfy
\[
 B_N^*\le(\delta r_0)^{-p}+\theta\max_{k<N}B_k^* .
\]
The base cases are bounded by $N_0^p$, and $\theta<1$ proves the
uniform bound. The induction retains only one rounding or base-case
error regardless of the number of unsuccessful trials.
\end{proof}

\begin{proposition}\label{prop:smoothing}
Let $X\in L^p$, $D\in L^{2p}$, $\E[D\mid X]=0$, and let the pair be
independent of $M_N$. For every $b>0$,
\begin{equation}\label{eq:smoothing}
 W_p(X+bM_N,X+D+bM_N)
 \le C_p\left(\frac bN+\frac{\|D\|_{2p}^2}{b}\right).
\end{equation}
For an independent copy of $Z$ in place of $M_N$ the estimate holds
without $b/N$.
\end{proposition}

\begin{proof}
Realize Lemma~\ref{lem:extraction} independently of $(X,D)$. Replacing
$M_N$ by $T+RS$ on both sides costs at most $2b/N$ in total.
Condition on $(X,T,R)$. Up to translation, the two resulting laws are
those of $bRS$ and $bRS+D$ under this conditioning. The conditional
noise is centered and independent of $S$. Scaling Lemma~\ref{lem:bump}
bounds the conditional cost to the power $p$ by
\[
 C_p(bR)^{-p}\E[|D|^{2p}\mid X].
\]
To mix these couplings measurably, one may use the conditional quantiles
with a common fresh uniform variable. The infimum defining a quantile
can be taken over rational thresholds. For almost every conditioning value the quantile
coupling is optimal on the line \cite[author version, p.~2]{FJ}.
The mixture need only be an admissible coupling.
The expectation of the displayed bound factors
by independence of $R$ and $X$. Take the $p$th root and use
\eqref{eq:extraction} to obtain \eqref{eq:smoothing}. For the last
assertion, the two additional replacement errors together are at most
$2bW_p(M_N,Z)$, which tends to zero by \eqref{eq:residual}.
\end{proof}

\section{The transport rate and its constant}\label{sec:transport}

\begin{proposition}\label{prop:order}
For every fixed $1\le p<\infty$, $\sup_{N\ge1}W_p(M_N,Z)/s_N<\infty$.
\end{proposition}

\begin{proof}
Fix $0<\delta<1/8$. For a given root split again label the two sizes
$j\le k$, and set $a=j/N$, $b=k/N$. We compare the child sum with
$aZ_1+bZ_2$ for independent copies of the limit, keeping the same toll.
The intermediate law is that of $aZ_1+bM_k'$ with independent summands.

First apply \eqref{eq:smoothing} with $X=aM_j$, $D=aD_j$ from
\eqref{eq:residual} and independent smoothing variable $M_k'$.
The cost is bounded by
\[
 C_p\left(\frac b k+\frac{a^2s_j}{b}\right)
 =C_p\left(\frac1N+\frac{aL_j}{bN}\right)\le 2C_ps_N .
\]
For the second replacement, if $a\ge\delta$ use the limit version
of Proposition~\ref{prop:smoothing} with $X=bM_k'$, $D=bD_k'$ and
an independent $Z_1$ scaled by $a$. This costs at most
$C_pb^2s_k/a\le C_ps_N/\delta$. If $a<\delta$, couple the larger
child optimally to its limit and leave $aZ_1$ unchanged, at cost
$bW_p(M_k,Z)$. The two estimates combine by the triangle inequality
through the intermediate law.

Finally compare the mixture of the two limit children and the discrete
toll with $Z$. Restore the original orientation using exchangeability.
For $U$ uniform on $(0,1)$ take $J=1+\lfloor(N-1)U\rfloor$ and use the
same two independent limit variables in the discrete and continuous
splits, independently of $U$. The difference in coefficients is bounded
by $1/N$. The uniform toll estimate $c_N(J)=g(J/N)+O(1/N)$ and the
modulus of continuity $O(t(1+|\log t|))$ of $g$ at distances $t\le1/2$
bound the toll difference by $C s_N$. The modulus follows by integrating
$g'(u)=2\log(u/(1-u))$ over an interval of length $t$. Thus this final
transport cost is at most $C_p s_N$.

Put $A_N=W_p(M_N,Z)/s_N$. For the discrete mixture, average the $p$th
powers of the conditional costs and apply Minkowski's inequality to
separate the recursive term. Since $\Pr(a<\delta)\le4\delta$ and
$b s_k/s_N=L_k/L_N\le1$, we obtain
\begin{equation}\label{eq:recursion}
 A_N\le C_{p,\delta}+(4\delta)^{1/p}\max_{1\le k<N}A_k
 \qquad(N\ge2).
\end{equation}
The coefficient is less than one and $A_1$ is finite, proving the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rates}]
It remains to identify the Wasserstein constant.
Since $Y_n=(1+1/n)M_{n+1}$ and $\sup_N\|M_N\|_p<\infty$ by
\eqref{eq:residual}, the change of normalization costs at most $C_p/n$.
Thus $W_p(Y_n,Z)\le C_p r_n$ for $n\ge2$.

Let $F_n$ denote the distribution function of $Y_n$. Fix $0<u<1$ and
put $x=F^{-1}(u)$. For any fixed real $y$, \eqref{eq:cdf} gives
\[
 F_n(x+r_n y)=u+r_n\{y f(x)-f'(x)\}+o(r_n).
\]
Since $f(x)>0$, taking $y=f'(x)/f(x)\pm\epsilon$ puts the two
distribution values strictly on opposite sides of $u$ for all large $n$.
This brackets the quantile even at a lattice jump. Hence
\begin{equation}\label{eq:displacement}
 V_n(u):=\frac{F_n^{-1}(u)-F^{-1}(u)}{r_n}
 \longrightarrow \frac{f'(F^{-1}(u))}{f(F^{-1}(u))}.
\end{equation}
The same quantile coupling is optimal for every finite exponent
\cite{FJ}. Applying Proposition~\ref{prop:order} and the normalization
bound at exponent $2p$ gives
\[
 \int_0^1 |V_n(u)|^{2p}\dd u
 =\left(\frac{W_{2p}(Y_n,Z)}{r_n}\right)^{2p}\le C_{2p}.
\]
Thus the $p$th powers are uniformly integrable. Integrating
\eqref{eq:displacement} after taking absolute $p$th powers gives
\[
 \lim_{n\to\infty}\left(\frac{W_p(Y_n,Z)}{r_n}\right)^p
 =\int_{\R}\left|\frac{f'(x)}{f(x)}\right|^p f(x)\dd x.
\]
This integral is finite by the same moment bound and strictly positive
since $f$ is smooth, positive and nonconstant.
\end{proof}

\section{Scope and further questions}

The transport proof gives more than convergence of the norms. The
normalized quantile differences in \eqref{eq:displacement} converge
in $L^p(0,1)$ for each fixed finite $p$, by the same uniform
integrability argument applied to the differences from the limit.
At $p=2$ the squared constant is the Fisher information for translation
of the limiting density. Neither the moment estimates nor the choice of
smoothing component are uniform in $p$. Indeed, at each finite input
size the cost is bounded, whereas $Z$ has unbounded support.

There are two natural next scales. In the CDF and the quantiles,
the lattice spacing becomes visible at order $1/n$. It would be
useful to separate that oscillation from a further smooth correction.
For the individual probabilities, one can ask how far into either
tail a relative approximation holds. The absolute errors in
\eqref{eq:cdf} and \eqref{eq:mass} alone do not answer this question.

\paragraph{AI assistance.}
OpenAI Codex contributed proof arguments and manuscript text and
assisted with literature searches, finite-law checks and internal
proof audits.

\end{document}